\documentclass[11pt]{article}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,xcolor,fancyhdr,graphicx,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{accent}{HTML}{8C361D}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Sparse Fourier Models Fail on Normalized Collatz Cycles}}

\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\sffamily\bfseries NUMBER THEORY \quad / \quad DISCRETE DYNAMICS}\par\medskip
{\noindent\color{ink}\raggedright\huge\bfseries Sparse Fourier Models Fail on Normalized Collatz Cycles\par}
\medskip\noindent Akram Younso \quad Project director and contact \quad \href{mailto:AkramYounso@protonmail.com}{\small AkramYounso@protonmail.com}\par
\noindent{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}\par
\noindent{\color{accent}\rule{\linewidth}{.65pt}}
\begin{abstract}
For each fixed number of temporal Fourier modes, the best root mean square error on a normalized primitive positive Collatz cycle grows at least as a positive power of its odd period. The result allows arbitrary peak ratios and small rational denominators. For integer cycles we also bound the number of accurate predictions below a moving height cutoff. Combined with a peak occupation estimate, this forces large errors on high excursions of cycles with sufficiently small peak ratio. Explicit rational cycles show why the denominator restriction matters.
\end{abstract}
\section*{1. What a sparse model would have to predict}

Take a positive orbit of least period \(K\) under the odd map
\(x\mapsto(3x+1)/2^{v_2(3x+1)}\). Write \(S\) for the total halvings, \(E_j\) for the first \(j\) halving counts added together, and \(\theta=\log_2 3\). For rationals we require odd
numerators and odd denominators. We compare values at successive odd
dates, after removing the multiplicative drift of the prescribed halving
counts. Section 2 defines the resulting signal \(Y\) with a fixed mean
normalization. In the integer case its scale is comparable to the harmonic
mean of the odd values, by the product formula in that section.
The error in this paper is absolute in the normalized units.

\textbf{Theorem 1 (spectral tail).} Fix \(d\ge1\). There is an
\(\epsilon_d>0\) such that, for all sufficiently large \(K\),
\[
             \min_{|J|\le d}\ \sum_{j\notin J}|\widehat Y(j)|^2
                         > K^{2\epsilon_d}.                         \tag{1}
\]
Frequencies are residues modulo \(K\). The error here is absolute,
in units of the additive term at a phase of harmonic-mean height.
There is no assertion of a positive \emph{relative} error.

\textbf{Denominator form.} The conclusion still holds for positive
primitive rational cycles with common odd denominator
\(A\le K^{\epsilon_d}\) in lowest terms, odd numerators and
actual valuations. Hence for \emph{any} word of positive valuations
of least period \(K\) and sum \(S>K\theta\), a fit this accurate
forces
\[
  \frac{2^S-3^K}{\gcd(2^S-3^K,\ \sum_{j=0}^{K-1}3^{K-1-j}2^{E_j})}
        >K^{\epsilon_d}
\]
for large \(K\). Indeed the ratio is precisely the denominator of
the positive periodic rational solution. This follows by composing
the affine rows at each rotation. The rotated forcing numerators
are odd and \(2^S-3^K\) is coprime to six, so the denominators are
the same at each rotation, and the prescribed valuations are exact.
In Section 7 we construct arbitrarily long positive rational cycles with
uniformly bounded error against a single constant.

Here the minimum is over subsets of residues modulo \(K\) and
\[\widehat Y(j)=K^{-1}\sum_{t=0}^{K-1}Y_t\exp(-2\pi ijt/K).\]
By orthogonal projection the square root of the left side is the
smallest root mean square error of any fitted sum of at most \(d\)
temporal characters. The rational comparison at the end shows why
integrality matters.

\textbf{Approach and context.} The periodic word formula goes back to
Böhm and Sontacchi {[}1{]}. We use Rhin\textquotesingle s classical lower bound on
linear forms in two logarithms {[}2{]} to keep a phase denominator
polynomially large. The proof combines a discrete differencing
estimate in the tradition of van der Corput {[}3{]} with the low-bit
constraints of the odd map. Tao {[}4{]} uses Fourier methods for probability
laws of Syracuse variables. Here the transform is in the time variable
on a single periodic orbit. The conclusion concerns fitted characters
on that orbit and does not exclude the orbit itself.

\section*{2. Normalize without restricting the height ratio}

Write \(x_t\) for the odd phases, \(2^{e_t}x_{t+1}=3x_t+1\),
\(s=S/K=K^{-1}\sum_{t<K}e_t\), \(\theta=\log_2 3\). Use
\(E_0=0,\ E_{t+1}=E_t+e_t\) and extend around the cycle.
Put
\[
  \gamma=3/2^s,\qquad H=1/(2^s-3),\]
\[ Y_t=\lambda x_t\,2^{E_t-st},\qquad w_t=\{ts\},\qquad
  V_t=2^{w_t}Y_t=C_t x_t,\quad C_t=\lambda 2^{E_t-\lfloor ts\rfloor}.
\]
Choose the power of two \(\lambda\), allowing a negative exponent,
so that \(128H\le\overline Y<256H\), with the bar denoting
the mean over a full lap. Thus \(Y,V,C\) are
\(K\)-periodic. The variables \(V_t\) need \textbf{not} be integers
at all phases. We will apply the congruence only where they are.
The row and its positive input are
\[
            Y_{t+1}=\gamma Y_t+I_t,\qquad
            I_t=\gamma Y_t/(3x_t)=2^{-s-w_t} C_t.                  \tag{2}
\]

Write \(k\) for the reduced denominator of \(s\). For all
sufficiently large \(K\) in the integer case,
\[
 \sum_{t<K}1/x_t=O(1),\qquad K\ll H\ll k^{373},\qquad
 H\asymp Y_t,\qquad k\ge K^{1/374},\qquad
            32\le K^{-1}\sum_{t<K}I_t\ll 1 .                       \tag{3}
\]

To prove the first bound, use the shortcut map on integers, with
even branch \(x/2\) and odd branch \((3x+1)/2\). It is injective
on the cycle, including even entries. In every \(2^b\) consecutive
integers the parity strings of length \(b\) occur once each.
Indeed two starts with the same string differ by a multiple of
\(2^b\), by subtracting their affine rows. At \(X\ge4\) take
\(b=\lfloor\log_2 X/2\rfloor\). The number of starts through
\(X\) with more than \(3b/5\) odds is \(O(X c^b)\) for an
absolute \(c<1\). Weight a string with \(a\) odds by \((3/2)^a\)
and use \(c=(5/4)/(3/2)^{3/5}<1\). The other starts have
shortcut endpoint at most \(2X(3^{3/5}/2)^b\), since after
\(b\) rows the unrolled additive contribution is at most \(3^a\)
and \(2^b\le X\). The endpoint count also bounds the number
of those starts on the cycle. Thus \(O(X^{1-\delta})\) cycle
entries lie below \(X\), for some absolute \(\delta>0\).
Sum the reciprocals in dyadic intervals.

The logarithm of the odd product gives
\(K(s-\theta)\ln 2=\sum_t\ln(1+1/(3x_t))=O(1)\).
This implies \(s\to\theta\) from above and \(H\gg K\).
For \(p=ks\), Rhin\textquotesingle s bound {[}2{]} gives
\(0<p\log 2-k\log 3\gg k^{-13.3}\) once \(s\) is close to
\(\theta\), as \(p\le 2k\) and \(k\to\infty\) by irrationality.
The mean value theorem gives \(H\ll k^{14.3}\). We deliberately
use the weaker exponent 373 throughout to leave ample margin.
Over any arc of a lap the variation in \(\log Y_t\) is bounded
by \(K|\ln\gamma|+\sum_t\ln(1+1/(3x_t))=O(1)\).
Finally (2) gives mean input \((1-\gamma)\overline Y\), with
\(1-\gamma=2^{-s}/H\). This proves (3).

For the denominator form, assume \(A\le K^{1/1000}\). Distinct
positive numerators give \(\sum_t1/x_t\ll A\log(2K)\) by harmonic
summation. Thus \(s\to\theta\), \(H\gg K/(A\log(2K))\ge K^{0.99}\)
eventually and \(H\ll k^{373}\) as before. In particular
\(k\ge K^{1/380}\) for all large \(K\). The mean input bound in
(3) is unchanged because we used mean normalization. We will not
use a uniform bound for \(Y_t/H\) in this more general case.

\section*{3. A short direction seeing the baseline phase}

We need an elementary fact about a cyclic subgroup of a torus.
Fix \(n\), and take the points
\[
       (ts,tj_1/K,\ldots,tj_{n-1}/K)\pmod1,\qquad 0\le t<K,
\]
where the \(j_i\) are arbitrary integers. Put
\[
 \tau_0=1/(10^4 n),\qquad \tau_{i+1}=\tau_i^2/(10^{10}n)
                   \quad(0\le i\le n).
\]
For some \(\tau=\tau_i,\ \sigma=\tau_{i+1}\) and
\(\nu=3n\sigma\), there is an integer shift \(q\) and real
representatives \((b_0,\ldots,b_{n-1})\) of its torus point with
\[
           0<K^{-\tau-\nu}\le b_0,\qquad
                     |b_j|\le 2K^{-\tau}.                          \tag{4}
\]
It is important that the \textbf{first} coordinate has a lower bound.

Use the lattice consisting of all lifts to \(\mathbb R^n\) of
the subgroup. At each scale \(\tau_i\) form the real span of the
lattice vectors of Euclidean length at most \(K^{-2\tau_i}\).
The \(n+2\) spaces are nested, so two consecutive spaces coincide.
Call this common space \(U\), and take the parameters above.

Let \(a\) be the length of the orthogonal projection of the first
unit vector onto \(U\). Partition the unit cube into
\(O_n(K^{2n\sigma})\) smaller cubes of diameter at most
\(K^{-2\sigma}\). Differences inside one cube lie in \(U\).
Thus the first coordinates there have diameter at most
\(a K^{-2\sigma}\). They belong to the \(k\)-point grid and
the cubes must cover this entire grid. Since \(k\ge K^{1/380}\)
and \(2n\sigma<1/380\),
\[
                    1\ll_n K^{2n\sigma}(a+1/k).
\]
In particular \(a\gg_n K^{-2n\sigma}\). Take the vector of length
\(K^{-\tau}\) in the direction of that projection. Express it
in a basis of \(U\) consisting of lattice vectors of length at
most \(K^{-2\tau}\), and round the coefficients to integers.
The error is \(O_n(K^{-2\tau})\). This proves (4), including
its sign.

\section*{4. Sparse real modes cannot concentrate on short residue arcs}

Let \(Z_t\) be a real Fourier polynomial on the temporal group
with at most \(n-1\) frequencies in a conjugation-stable list
and coefficients \(O(H)\). Write \(f_t=2^{w_t}Z_t\).
We claim that for some fixed \(0<\kappa<1/10\) depending only
on \(n\), any \(2\le Q\le K^{1/10}\), real \(a\), and
\(1\le B\le Q/16\), the fraction of indices satisfying
\[
           |f_t|\ge H,\qquad
           \operatorname{dist}(f_t-a,Q\mathbb Z)\le B
\]
is
\[
                           O_n(B/Q+K^{-\kappa}).                    \tag{5}
\]
The coefficient bound is understood with a fixed constant. We
include details since the frequencies need not be separated or
individually small.

Take \(q,b_j\) from (4) with these frequencies and pad the list
with zeros as needed. Set
\[
 J=\lceil 380/\tau\rceil,\quad D=J+n,\quad
 L=\lfloor K^{\tau-2\nu D}\rfloor .
\]
Here \(D\le382/\tau\), \(2\nu D<\tau/2\) and
\(\nu D+2\nu D^2<1/10\) by the choice of scales.
Average over windows \(t,t+q,\dots,t+(L-1)q\) with uniform \(t\).
Each position is uniform. Discard windows crossing the phase cut,
of fraction at most \(Lb_0+1/k=O(K^{-2\nu D}+1/k)\).
On a remaining window the values are samples of
\[
  f(x)=\sum_j a_j\exp(\lambda_j x),\qquad
  \lambda_j=b_0\ln2+2\pi i b_j,\qquad |a_j|\ll H,
                            \quad 0\le x\le L-1.
\]
Indeed the initial phases and \(2^{w_t}\) enter the coefficients.
Opposite frequencies have opposite small angular increments,
so the entire function on this interval is real. A self-opposite
frequency necessarily has increment zero.

\subsection*{Some high derivative is large}

Suppose the window contains a point \(x_0\) with \(|f(x_0)|\ge H\).
All roots satisfy \(|\lambda_j|\ge b_0\ln 2\).
Use the polynomial \(P(X)=\prod_j(1-X/\lambda_j)\), counting just
the listed modes. It annihilates \(f\) as a differential operator.
Modulo \(P\), write \(1=X^J R(X)\) with \(\deg R<\deg P\).
In detail, truncate the Taylor series of \(1/P\) through degree
\(J-1\) to \(T\). Then \(R=(1-PT)/X^J\).
The coefficient at \(X^i\) of \(R\) is \(O_n(b_0^{-J-i})\)
by multiplying the geometric series. The orders, though large,
are bounded solely in terms of \(n\). This argument does not
divide by differences between roots. Applying the identity at
\(x_0\), some \(J\le j\le D\) satisfies
\[
    \Lambda:=|f^{(j)}(x_0)|\gg_n H K^{-j(\tau+\nu)}.
\]
On the window \(|f^{(j+1)}|\ll_n H K^{-(j+1)\tau}\) by (4),
so \(L\sup|f^{(j+1)}|=o(\Lambda)\). The \(j\)-th derivative
has constant sign and magnitude comparable with \(\Lambda\).

For every integer \(1\le u\le Q\), put \(g=u f/Q\) and
\(\Delta=u\Lambda/Q\). Uniformly for large \(K\),
\[
  |g^{(j)}|\asymp\Delta,\quad |g^{(j+1)}|\ll\Delta/L,\quad
           \Delta\le K^{-5},\quad \Delta L^j\ge K^{1/2}.            \tag{6}
\]
The upper bound follows from \(H\ll K^{373}\) and \(j\tau\ge380\).
The lower uses \(H\gg K^{0.99}\), \(Q\le K^{1/10}\) and the displayed
bounds involving \(D\).

\subsection*{Cancellation on the window}

We give the differencing estimate for (6). Write \(e(x)=\exp(2\pi i x)\).
Set
\[
                 R_0=\lfloor(\Delta^{-1}L^{-1/2})^{1/(j-1)}\rfloor .
\]
Then \(L^{1/j}\le R_0\le L\) for large \(K\). For any sequence
bounded by one, supported on an interval of length at most \(L\),
the square of the absolute sum divided by \(L^2\) is bounded by
an absolute constant times
\[
 \frac1{R_0}+\frac1{R_0}\sum_{h=1}^{R_0}
           \frac1L\left|\sum_i z_{i+h}\overline z_i\right| .
\]
Indeed average the sum over \(R_0\) translates, use Cauchy on
at most \(2L\) positions and expand. Each difference occurs at
most \(R_0\) times. Iterating this inequality \(j-1\) times
using Jensen for the averages bounds the \(2^{j-1}\)-th power of
the normalized absolute sum for \(e(g)\) by a constant depending
only on \(j\) times \(1/R_0\) plus the average of the final
normalized absolute sums.

Outside a fraction \(O_j(L^{-1/(4j)})\) of lag tuples, every lag
lies between \(R_0 L^{-1/(4j)}\) and \(R_0\). On the remaining
interval the differenced phase \(G\) has derivative of constant
sign and size comparable with
\[
        U=\Delta\prod_{i=1}^{j-1}h_i,\qquad
                L^{-3/4}\ll_j U\ll L^{-1/2}.
\]
It also has \(|G''|\ll U/L\). These follow by integrating
\(g^{(j)},g^{(j+1)}\) over the lag box. The integral of \(e(G)\)
is \(O(1/U)\) by integration by parts. Its difference from the
sum is \(O(1+LU)\) by the derivative bound on unit intervals.
Empty intersections cost zero. After division by \(L\) this
gives \(O_j(L^{-1/4})\). Taking the indicated root proves a
power saving in \(L\), hence in \(K\), uniformly over all
choices of the frequencies.

To get (5), take \(r=\lfloor Q/(8B)\rfloor\) and average
\(\left|r^{-1}\sum_{0\le i<r} e(i(f-a)/Q)\right|^2\) on the
window. Each required hit contributes at least \(1/2\) by
real parts. The zero-frequency coefficient is \(1/r\) and the
sum of all absolute coefficients is one. The other modes have
the saving just proved. Windows with no point of size at least
\(H\) contribute no hits. Averaging over starts, allowing the
discarded windows and taking a common smaller positive exponent
over the finitely many scales proves (5).

\section*{5. A finite-mode approximation would expose many congruences}

Use normalized counting measure on the lap. Suppose (1) fails.
Let \(Z\) be the Fourier truncation to the proposed indices
together with their negatives, so \(Z\) is real with at most
\(2d\) modes. It has \(\|Y-Z\|_2\le K^\epsilon\), where
\[
       n=2d+1,\qquad \alpha=\kappa/10,\qquad
       \epsilon=\alpha/1000,\qquad a=5\epsilon .
\]
The exponents in (5) may be reduced as needed. Assume
\(A\le K^\epsilon\), including \(A=1\). The coefficients of
\(Z\) are \(O(H)\) by positivity and mean normalization. Each coefficient of
\(Z_{t+1}-\gamma Z_t\) is a coefficient of \(I\) by (2),
so is \(O(1)\) by positivity and (3). Consequently
\[
              \|I\|_2\ll_d K^\epsilon.                             \tag{7}
\]
This is where using the \textbf{actual} Fourier coefficients matters.

Put \(L=\lfloor\alpha\log_2 K\rfloor\). Select phases satisfying
\[
    Y_t>2H,\quad 1\le I_t\le K^a,\quad I_{t+L}\le K^a,\quad
                       |Y_t-Z_t|\le K^a.                            \tag{8}
\]
The input mass received below \(2H\) with input at most \(2H\)
is bounded by clipping the sequence. Pointwise,
\[
 \min(Y_{t+1},4H)\ \ge\ \gamma\min(Y_t,4H)
       + I_t\,1_{\{Y_t\le2H,\ I_t\le 2H\}}.
\]
By periodicity, the mean of the last term is at most
\(4H(1-\gamma)\le4/3\). Since \(K^a\le2H\), the excluded mass
measured with weight \(I_t\) is at most
\(1+4/3+O_d(K^{2\epsilon-a})\) in normalized counting measure.
For the three upper tests use
\(1_{|U|>K^a}\le |U|/K^a\) followed by Cauchy and (7).
By (3) the selected fraction is therefore \(\gg K^{-a}\).
This argument allows arbitrary exceptional heights away from
the selected phases. In particular no positive unweighted
density of small odd states was assumed.

On a selected phase \(C_t=2^{s+w_t}I_t\) is an \textbf{integer} power
of two between 1 and \(8K^a\). The
total actual halving count \(b\) on this interval satisfies
\[
 L\le b=\lfloor(t+L)s\rfloor-\lfloor ts\rfloor
          +\log_2(C_{t+L}/C_t)
           \le sL+1+\log_2(8K^a)\le1.59L
\]
eventually. Here \(a/\alpha=0.005\) and \(s\to\theta<1.585\).
We do not require a lower estimate on \(b\) beyond positivity
of the valuations.

For each possible \(b\) separately, write \(Q=2^b\).
The \(L\) positive valuations with that sum give at most
\(\binom bL\) words, and each fixes the numerator \(A x_t\bmod Q\) by the
affine equation with additive constant \(A\). Since \(2^L\binom bL\le3^b\) and
\(\theta-1/1.59<0.96\), this gives at most \(Q^{0.96}\)
residues. Varying the integer scale \(C_t\) adds a factor
\(O(\log K)\). On (8),
\[
                   |2^{w_t}Z_t-V_t|\le2K^a .
\]
In particular \(|2^{w_t}Z_t|\ge H\). The possible residues of
\(A V_t\) give arcs for \(2^{w_t}Z_t\) of radius \(2K^a\) and
period \(Q/A\), which is at least \(K^{\alpha-\epsilon}/2\) and
at most \(K^{1/10}\). Thus (5), applied separately at each possible
precision and to each allowed residue, bounds the selected fraction by
\[
 O_d\left((\log K)^2
    [K^{a+\epsilon-0.04\alpha}+K^{1.59\alpha-\kappa}]\right)
                            = o(K^{-a}).
\]
This contradicts (8) and proves (1).

The normalization is essential. On an unrestricted cycle even a
single \(C_t\) may have a very large power of two in its denominator.
It is (7) and the input mass in (8) that justify the integer
residue argument. No estimate here is a bound on the number of
cycles, and there is no corresponding estimate for a general
trajectory from an arbitrary seed.

\section*{6. A bound on the number of accurate predictions}

\textbf{Theorem 2.} On primitive integer cycles let \(a=\alpha/1000\),
where \(\alpha\) is as in the proof of Theorem 1 for \(d\) frequencies.
Take any real or complex sum \(Z\) of at most \(d\) characters with
coefficient moduli at most \(256H\). There are \(O_d(K^{1-a})\) dates
at which both
\[
             x_t\le K^a H,\qquad |Y_t-Z_t|\le K^a
\]
hold. The conclusion includes every Fourier truncation. For a general
sum take the real part, which cannot increase error and uses at most
\(2d\) characters.

\textbf{Proof.} In the integer case \(Y_t\asymp H\) uniformly. Thus the
height restriction implies \(C_t\gg K^{-a}\).
Since the mean of \(I\) is bounded, discard \(O(K^{1-a})\) dates at
which either \(C_t\) or \(C_{t+L}\) exceeds \(K^a\), using the same
\(L=\lfloor\alpha\log_2 K\rfloor\) as before. On what remains,
\(b\le sL+2a\log_2 K+O(1)\le1.59L\). The lower bound \(b\ge L\)
is unchanged. There are \(O(\log K)\) possible dyadic scales \(C_t\).
For a given scale and a residue \(x_t\equiv u\bmod Q\), the values
\(V_t\) lie in \(C_tu+C_tQ\mathbb Z\), even for a fractional scale.
The period lies between a constant times \(K^{\alpha-a}\) and
\(K^{1.59\alpha+a}\). Apply (5) with this period and radius \(2K^a\).
If the lower bound on \(Y_t/H\) is smaller than one, multiply the
sum, periods and radii by the same fixed constant so that the size
test in (5) holds. Summing over the same \(Q^{0.96}\) residue bound
at each precision gives a fraction
\[
 O_d((\log K)^2(K^{2a-0.04\alpha}+K^{1.59\alpha-\kappa}))=o(K^{-a}).
\]
Restoring the discarded dates proves the theorem.

\textbf{Corollary (prediction on high excursions).} Put \(m=\min x_t\).
On cycles with \(K\ge m^{0.4999995}\) and sufficiently large \(m\),
for every such model more than \(K/40000000\) dates satisfy
\[
 x_t>5.8207m,\qquad
 \bigl(x_t>K^aH\ \text{or}\ |Y_t-Z_t|>K^a\bigr).
\]
Indeed the segment theorem of {[}5{]} supplies more than \(K/20000000\)
high dates. Remove the exceptions of Theorem 2. Since \(2^s\le3+1/m\)
by the product formula, \(H\ge m\). In particular if
\(\max x_t/m\le K^a\), the prediction error alone must exceed
\(K^a\) at all but a vanishing fraction of the high dates. This
conclusion holds simultaneously for any list of up to \(K^{a/2}\)
candidate models by the union bound. Under the curve-period input
spelled out in {[}5{]}, the length condition follows for all sufficiently
large minima. Neither spectral theorem uses this input.

\section*{7. A rational control at the actual low valuations}

For every sufficiently large prime \(K\), take
\(S=\lceil K\theta\rceil\). Write \(q_i=2^{\lfloor(i+1)s\rfloor-
\lfloor is\rfloor}\), \(h_i=2^{-w_i}\). The \(q_i\) are 2 and 4.
Each 2 is followed by a 4 since \(s>3/2\), and the last divisor
is 4. Group every 2 with the next 4, leaving single 4\textquotesingle s.

Pick \(C_i\) constant on each group with value 1 or 2. Maintain
the running sum of \(C_i h_i-1\). If its value just before a
group is nonnegative, choose 1, otherwise choose 2. Since
\(1/2\le h_i\le1\), every group moves the sum toward zero with
step size at most two. This works also with \(h_i\) rounded down
to a multiple of \(2^{-b}\) where \(2^b\ge16K\), since the
rounded value is still at least \(1/2\). The error in any prefix
is at most \(2K/2^b\). Thus every prefix, including one ending
inside a group, has true discrepancy at most four. Setting
\(d_i=C_i h_i\), every cyclic arc therefore satisfies
\[
           \left|\sum_{\rm arc}(d_i-\bar d)\right|\le12,
                   \qquad |\bar d-1|\le4/K .
\]
Indeed use the difference of two prefixes and a coefficient
of magnitude at most one times the whole-lap discrepancy.

Use the actual exponents \(2^{e_i}=q_i C_{i+1}/C_i\), cyclically.
These are at least 2 by construction and their product is \(2^S\).
Take the positive rational periodic solution described at the start
of the note. Its least period is \(K\) since any shorter period
dividing \(K\) would contradict \(\gcd(S,K)=1\). In the temporary
normalization \(\lambda=C_0\), its values \(Y_i=h_i C_i x_i\)
satisfy (2) with \(I_i=2^{-s}d_i\), and \(\bar Y=H\bar d\).
By summing the recurrence backwards,
\[
   Y_i-\bar Y=2^{-s}\sum_{j\ge0}\gamma^j(d_{i-1-j}-\bar d),
              \qquad |Y_i-\bar Y|\le12\,2^{-s}.
\]
All partial sums of the centered terms have magnitude at most
12 by periodicity, so the estimate follows by summation by parts.
As \(H\ge K/3\) (use \(2^{1/K}\le1+1/K\)), the odd peak ratio
is at most \(4+O(1/K)\). Switching to the mean normalization of
Section 2 multiplies the error by a bounded power of two.

Thus there are unbounded primitive periods of positive rational
solutions satisfying \emph{all} the low valuation equations and having
bounded absolute error against one constant. Their denominators
must grow at least as a fixed positive power of \(K\) by (1).
The test distinguishes the denominator of the full return.
It does not force spectral concentration in an unknown integer cycle.

\section*{8. Verification scope}

The supplement checks rational inequalities, the differential
polynomial identity and periodic examples. Lean checks the rational
clipping and mass estimates, a spacing budget and the finite
subtraction in the excursion corollary. The analytic proofs above
are written arguments.

\section*{References}
\begin{enumerate}
\item C. B\"ohm and G. Sontacchi. \href{https://www.bdim.eu/item?fmt=pdf&id=RLINA_1978_8_64_3_260_0}{On the existence of cycles of given length in integer sequences like $x_{n+1}=x_n/2$ if $x_n$ even, and $x_{n+1}=3x_n+1$ otherwise}. Rend. Accad. Naz. Lincei 64 (1978), 260--264.
\item G. Rhin. Approximants de Pad\'e et mesures effectives d'irrationalit\'e. S\'eminaire de Th\'eorie des Nombres, Paris 1985--86, Progress in Mathematics 71 (1987), 155--164. For the form used here see also \href{https://hexagonmath.org/pdf/2612.11623v1}{Hexagon 2612.11623v1}, p.~3.
\item S. W. Graham and G. Kolesnik. Van der Corput's Method of Exponential Sums. Cambridge University Press, 1991.
\item T. Tao. \href{https://arxiv.org/abs/1909.03562}{Almost all orbits of the Collatz map attain almost bounded values}. Forum of Mathematics, Pi 10 (2022), e12.
\item A. Younso (project director) and OpenAI Codex. \href{https://github.com/Aky-lab/collatz-peak-occupation/releases/tag/v1.0}{High excursions in Collatz trajectories and cycles}, companion preprint, Theorem 1.
\end{enumerate}

\section*{Research support}
We welcome support from AI research laboratories for model access and computing time to extend these arguments and their formal verification.
\end{document}